\documentclass[12pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[letterpaper,textwidth=5.7in,textheight=8.45in,centering,headheight=16pt,headsep=17pt]{geometry}
\usepackage{xcolor}
\definecolor{sea}{RGB}{12,79,93}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,pdfauthor={},pdftitle={Periodicity of tilings and spectra on the real line}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Scl}{\mathcal S}
\newcommand{\G}{\Gamma}
\newcommand{\La}{\Lambda}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\supp}{supp}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Periodicity of tilings and spectra]{Periodicity of tilings and spectra on the real line}
\date{}
\begin{document}
\begin{abstract}
Every translation set of a level-one tiling of the line by a measurable set of finite positive measure is periodic. Every orthonormal spectrum of such a set is periodic as well. We prove a local finiteness theorem in the measure metric. After normalization, all translation patterns of nearby tiles already occur for the original tile. For unit-weight tight exponential frames we obtain local finiteness below redundancy two, even under a one-sided perturbation of the domain. The proof constructs rapidly decreasing cardinal functions inside a common open set of Fourier tests. Integrating the tests over displacements yields a quadratic estimate on a half-line. A variable power of a band-limited multiplier turns this estimate into exponential decay, after which a Fourier gap gives uniqueness. We also construct a common spectrum for all tiles of a fixed translation set and give nonperiodic tight frames at every redundancy above two. For frames whose counting measures have locally finite Fourier support we prove periodicity also at two.
\end{abstract}
\maketitle
\section{Results and context}

A measurable fundamental domain for the integers can have a piece in every interval $[j,j+1)$ and no finite moment of positive order. Its translates by the integers still partition the line. If we forget the construction and retain only the measurable set, can a different set of translations tile the line without having a period? We show that no tile of finite measure admits this behavior. In fact, a single finite list suffices for all the tiles in a neighborhood of a given set of measure one.

We use Lebesgue measure throughout. Equalities between measurable sets are understood modulo null sets. Put
\[
 e(t)=\exp(2\pi i t),\qquad e_\lambda(t)=e(\lambda t).
\]
For a countable set $T$ of translations, a \emph{tile} satisfies
\begin{equation}\label{tiling}
 \sum_{t\in T}\one_E(x-t)=1\quad\text{for almost every }x\in\R.
\end{equation}
A \emph{spectrum} of $E$ is a set $\La$ for which $|E|^{-1/2}e_\lambda$, $\lambda\in\La$, form an orthonormal basis of $L^2(E)$. A positive period of a set $T$ is a number $p>0$ with $T+p=T$. When discussing multisets we require equality with multiplicities. A pattern is a translation class, denoted by brackets. No reflection or change of scale is implicit in brackets.

\begin{theorem}[Periodicity and local finiteness]\label{main}
Let $B\subset\R$ be measurable with $|B|=1$. There is a neighborhood of $B$ among sets of measure one, for the metric
\[
 d(E,B)=|E\mathbin{\triangle}B|,
\]
with the following properties.
\begin{enumerate}
\item The translation patterns of all level-one tilings by sets in the neighborhood form a finite list. Every one of them tiles with $B$.
\item The spectra up to translation of all sets in the neighborhood form a finite list. Every one of them is a spectrum of $B$.
\item There is one positive integer $N$ such that all the sets of sites in both lists have period $N$ with exactly $N$ representatives per period.
\end{enumerate}
In particular each of the properties of being a tile and of being spectral is closed in this metric.
\end{theorem}

The two lists may be empty. A tile of measure $s>0$ is normalized by replacing $(E,T)$ by $(s^{-1}E,s^{-1}T)$. For a spectrum the corresponding pair is $(s^{-1}E,s\La)$. The direction of this change of scale is important when comparing the two conclusions.

\begin{theorem}[A universal spectrum]\label{universal}
Suppose some measurable set of finite positive measure tiles with $T$. There is a set of frequencies determined by $T$ which is a spectrum for \emph{every} measurable tile of finite positive measure for $T$. When the measure is one, this spectrum can be chosen periodic, contained in $\Q$ and containing zero.
\end{theorem}

The finite input in Theorem~\ref{universal} is the mixed cyclotomic zero theorem of Hu, Li, Wang, Wang, Wu and Zhu \cite{Hu} and independently Prajapati \cite{Pra}. We give the argument needed here, following the latter proof. The reverse direction of the spectral set conjecture does not follow from this procedure. In particular, a different finite complement for each of a collection of fibres would not suffice in the reverse direction.

\subsection{Tight frames}
For a locally finite multiset $\La$ the equation
\begin{equation}\label{frame}
 \sum_{\lambda\in\La}\left|\int_E u(x)e(-\lambda x)\dd x\right|^2
   = A\int_E |u(x)|^2\dd x\qquad(u\in L^2(E))
\end{equation}
defines a tight exponential frame of bound $A>0$. We allow only coefficient one for each occurrence. Its redundancy in this convention is $A/|E|$. Testing a single frame vector shows $A\ge |E|$. Equality gives orthogonality to every other occurrence, and completeness follows from \eqref{frame}. Hence equality characterizes spectra.

\begin{theorem}[Local finiteness below two]\label{family}
Fix $0<|B|<\infty$ and $0<M<2|B|$. There exist $\delta>0$, a positive integer $N$ and a finite collection of patterns such that for every $E$ of finite positive measure with
\[
 |B\setminus E|<\delta
\]
and every frame \eqref{frame} with $A\le M$, the list $\G=A\La$ is simple, belongs up to translation to this collection and has period $N$ with $N$ representatives. The collection can be taken to consist precisely of the patterns $[A_0\La_0]$ obtained on $B$ with $A_0\le M$.
\end{theorem}

Here $A_0$ need not be $A$. For instance the list $A^{-1}\Z$ works on $[0,1]$ for every $A\ge1$, by restriction of the ordinary Fourier basis on $[0,A]$. We give an explicit test for the scales associated with a pattern. The proof of Theorem~\ref{family} imposes no separate smallness condition on $E\setminus B$.

\begin{theorem}[The threshold]\label{sharp}
On $[0,1]$, at bound two there are continuously many translation classes. At every $A>2$ there is a uniformly separated, nonperiodic solution of \eqref{frame} on $[0,1]$. Its counting measure has locally finite Fourier support.
\end{theorem}

There are two issues at two. The first is finiteness of the collection of translation classes. The second is periodicity of individual members. The first already fails for unions of two translates of the integers. We will prove an endpoint periodicity criterion for the second issue on general sets of finite measure. The hypothesis excludes frames having a repeated frequency. It is a hypothesis about \emph{all} the frames of bound $2|E|$ on that domain. There is also a criterion for an individual frame. At redundancy two on a set of measure one, finiteness of the Fourier support of its counting measure in $(0,1)$ forces periodicity, even with multiplicities (Theorem~\ref{finitelow}).

\subsection{Previous work}
Fuglede \cite{Fug} identified the correspondence between lattice tilings and lattice spectra. For the real line Lagarias and Wang \cite{LWline} proved periodicity and rational commensurability for bounded regions with null boundary. The work of Kolountzakis and Lagarias \cite{KLag} on compactly supported function tilings also gives the bounded measurable case, as explained in \cite[Remark 2.2]{DL}. In the spectral problem Bose and Madan \cite{BM} and Kolountzakis \cite{Kint} treated finite unions of intervals. Iosevich and Kolountzakis \cite[Theorem 1]{IK} proved periodicity for bounded measurable spectral sets on the line. Their use of a one-sided uniqueness principle is particularly relevant here.

For general integrable functions one encounters a different phenomenon. Kolountzakis and Lev \cite{KLnp} constructed a nonperiodic tiling by a positive integrable function and established rigidity under a finite local complexity assumption. They asked in \cite[Section 6.2]{KLsurvey} whether an indicator of finite measure could tile at level one without periodic structure. Theorem~\ref{main} answers this part of their question negatively. We use neither finite local complexity nor compact support. The question about arbitrary integer levels is distinct. Our tiling argument uses the full force of disjointness, including on very small pieces of the tile.

For frames the existence theorem of Nitzan, Olevskii and Ulanovskii \cite{NOU} allows two different frame bounds. In contrast, an exact identity gives an open family of Fourier tests. For a different approach to redundancy through weighted sampling and stability see Huang \cite{Huang}. Variable weights are not covered by Theorem~\ref{family}. At high redundancy we use the real zeros of an exponential polynomial, in the spirit of the crystalline measure constructions of Kurasov and Sarnak \cite{KS}. See also Alon, Cohen and Vinzant \cite{ACV} and Alon and Vinzant \cite{AV}.

The universal spectrum problem goes back to Lagarias and Wang \cite{LWfinite}. For further work on universal sets and finite factorizations see Pedersen and Wang \cite{PW} and Lagarias and Szab\'o \cite{LS}. The dimension matters, as seen in the work of Farkas, Matolcsi and M\'ora \cite{FMM}. For the one-dimensional passage between real, integer and cyclic problems see Dutkay and Lai \cite{DL}. We distinguish the contribution of the finite theorem \cite{Hu,Pra} from the unbounded periodicity step. We will also indicate exactly where the finite rationality theorem of Fu and Song \cite{FS} gives information beyond the rigidity of our finite phase equations.

\subsection{Outline of the argument}
A Fourier gap of the counting measure away from its mean gives a bounded discrepancy estimate. This alone leaves room for infinite freedom. We require a second property. On a compact subset of the open region where the Fourier equation holds, the exponentials indexed by the sites must satisfy a lower Riesz inequality. The two requirements involve the same frequencies, with room to increase the compact set slightly.

The lower inequality gives a test taking value one at a specified site and zero at all the others. Evaluating this test on two nearby configurations directly would control derivatives of the test. We first take a primitive of the difference. We then recover the displacement at the chosen site to first order, with a quadratic error at all sites. To make this work on just the right half of the line we modify each test far from its center. The modification has an order depending on the center and costs a fixed amount of Fourier support. It is this last step that allows exponentially good agreement without assuming exponential decay of a single band-limited test.

The proofs for tilings and frames separate only in verifying the lower inequality and its stability. In the tiling problem the crucial identity is an exact norm formula for translates of every measurable subset of the tile. For frames it is a strict diagonal dominance estimate in a matrix of squared Fourier coefficients.

\section{Common Fourier tests}

We write $\widehat h(\xi)=\int h(x)e(-x\xi)\dd x$ and
$\check h(x)=\widehat h(-x)$. For a locally finite configuration $\G$ let
$\mu_\G=\sum_{\gamma\in\G}\delta_\gamma$. A multiset is counted with its occurrences. Uniform bounds on the counts in intervals of length one imply that $\mu_\G$ is tempered. We write $K\Subset S$ for a compact subset of an open set $S$. Our test functions belong to the Schwartz space $\Scl(\R)$.

\subsection{Division for integrable kernels}
We give the local form of Wiener's division argument \cite{Wiener} that we will use. In particular we avoid multiplying arbitrary distributions by merely continuous functions.

\begin{lemma}\label{division}
Suppose $f\in L^1(\R)$ is nonnegative, $\int f=1$, and
\begin{equation}\label{fte}
 f*\mu_\G=1\quad\text{almost everywhere}.
\end{equation}
Suppose that $\mu_\G$ has bounded unit interval counts. If $g\in\Scl(\R)$ and $\supp\widehat g\Subset\{\widehat f\ne0\}$, then
\begin{equation}\label{test}
 g*\mu_\G=\int g
\end{equation}
everywhere.
\end{lemma}

\begin{proof}
Fix $\xi_0$ with $c=\widehat f(\xi_0)\ne0$. Choose $k$ Schwartz with $\widehat k=1$ near zero and write
\[
 k_\eta(x)=\eta e(\xi_0x) k(\eta x),\qquad \eta>0 .
\]
Changing variables after taking the absolute value gives
\[
 \|k_\eta*f-ck_\eta\|_1
 \le \int |f(y)|\,\|k(\cdot-\eta y)-k\|_1\dd y.
\]
The right side tends to zero by translation continuity and dominated convergence. In the unital algebra of finite complex measures the element
\[
 c\delta_0+(k_\eta*f-ck_\eta)\dd x
\]
is therefore invertible for small $\eta$, by the norm-convergent geometric series. Its transform agrees with $\widehat f$ on a neighborhood of $\xi_0$. Thus the transform of its inverse agrees there with $1/\widehat f$.

Cover the support of $\widehat g$ by finitely many such neighborhoods. Split $\widehat g$ by a smooth partition of unity. Convolve the inverse transform of each piece with the corresponding inverse measure. The sum $h$ is integrable and $g=h*f$ in $L^1$ by Fourier uniqueness. In particular $\int h=\int g$. For almost every $x$,
\[
 \int |h(y)|\sum_{\gamma\in\G} f(x-y-\gamma)\dd y
 =\|h\|_1 .
\]
This justifies the interchange of integral and sum. Equality of representatives up to null sets causes no problem, since there are only countably many sites. This proves \eqref{test} almost everywhere. On the left the defining sum converges locally uniformly by the count bound and rapid decay, proving equality everywhere.
\end{proof}

\begin{definition}\label{window}
A family of simple configurations has a \emph{common test region} $S$ if $S$ is a symmetric open neighborhood of zero and \eqref{test} holds for every member whenever $\supp\widehat g\Subset S$. It has a \emph{lower bound inside $S$} if some nonnegative even $\rho\in C_c^\infty(S)$ and $b>0$ satisfy
\begin{equation}\label{lower}
 \int \rho(\xi)\left|\sum_{\gamma\in\G} a_\gamma e(\gamma\xi)\right|^2\dd\xi
 \ge b \sum_{\gamma\in\G}|a_\gamma|^2
\end{equation}
for every member and every finitely supported complex family of coefficients.
\end{definition}

\begin{theorem}[A finiteness principle]\label{abstract}
A family with a common test region and a lower bound inside it has only finitely many translation classes. Its members have a common positive integer period $N$, with exactly $N$ sites per period.
\end{theorem}

We prove this result in Sections~\ref{sec:normalize}--\ref{sec:uniqueness}. No connectedness of $S$ is needed. In particular frequency components a long distance from zero are available for interpolation.

\begin{remark}
The lower bound forces a common separation constant. Indeed test the coefficients $1,-1$ at distinct $x,y\in\G$ to get
\[
 2b\le 4\pi^2|x-y|^2\int \xi^2\rho(\xi)\dd\xi.
\]
We will also derive separation directly in the applications, since the direct bounds help in constructing $\rho$.
\end{remark}

\subsection{Two sources of the test identity}
For a set $E$ of finite measure let
\[
 q_E=\one_E*\one_{-E},\qquad
 q_E(h)=|E\cap(E+h)|.
\]
It is a nonnegative continuous even function by $L^2$ translation continuity. We use repeatedly the estimates
\begin{align}
 \|q_E-q_B\|_\infty&\le 2|E\triangle B|,\label{overlap}\\
 q_B(h)&\le q_E(h)+2|B\setminus E|.\label{oneside}
\end{align}
For the second inequality every point counted on the left but missing on the right belongs to $B\setminus E$ or to its translate. The first follows by interchanging the sets.

If $|E|=1$ and \eqref{tiling} holds, convolution with $\one_{-E}$ gives $q_E*\mu_T=1$. The kernel has integral one and transform $|\widehat{\one_E}|^2$. For a spectrum of the same set, applying Parseval to each $e_x$ gives
\[
 |\widehat{\one_E}|^2*\mu_\La=1,\qquad
 \widehat{|\widehat{\one_E}|^2}=q_E.
\]
Thus the two kernels are Fourier transforms of each other. Both have value one at the origin and vanish at all nonzero site differences in their respective configurations. This gives separation for fixed $E$.

For \eqref{frame} we can test on \emph{any} subset $V\subset E$ of positive measure by extending functions by zero. Testing $e_x\one_V$ and scaling gives
\begin{align}
 f*\mu_\G&=1,\qquad \G=A\La,\label{normalized}\\
 f(t)&=\frac{|\widehat{\one_V}(t/A)|^2}{A|V|},
 &\widehat f(\xi)&=\frac{q_V(A\xi)}{|V|}.\label{fscale}
\end{align}
Here Plancherel gives $\int f=1$. The choice of $V$ will let us vary the original set while retaining a fixed test region.

\section{Discrepancy and the choice of origin}\label{sec:normalize}

Fix the data in Theorem~\ref{abstract}. We may suppose the family is nonempty. All constants until the end of its proof are uniform in the configurations. Choose an even nonnegative Schwartz function $\psi$ of integral one with Fourier support compactly contained in $S$. For instance take the squared modulus of the inverse transform of a nonzero even bump sufficiently close to zero and normalize. Write $D_0$ for an upper bound on the numbers of sites in intervals of length one.

\begin{lemma}\label{counts}
There is $C<\infty$ such that for every bounded interval $I=[u,v)$,
\[
 \big|\mu_\G(I)-(v-u)\big|\le C .
\]
In particular one can index $\G$ in strictly increasing order by $\Z$ with $|\gamma_j-j|$ uniformly bounded.
\end{lemma}

\begin{proof}
Integrate $\psi*\mu_\G=1$ over $I$ and subtract $\mu_\G(I)$. The difference of the counts in $I-t$ and $I$ is bounded by $2D_0(1+|t|)$, using the intervals swept by their endpoints. Integrating this bound against $\psi(t)$ proves the assertion. Both half-lines have infinitely many sites and every gap has bounded length. Choose $\gamma_0$ to be the first nonnegative site. Counting from $0$ to $\gamma_j$ for $j\ge0$ and from $\gamma_j$ to $0$ for $j<0$ proves the indexing estimate.
\end{proof}

Define the bounded right-continuous function
\[
 F_\G(t)=j-t\qquad(\gamma_j\le t<\gamma_{j+1}).
\]
In the notation $F_\G$ we keep the indexing as part of the data. Its distributional derivative is $\mu_\G-\dd t$. In particular $F_\G*\psi$ is constant. Denote this constant by $c_\G$. It is uniformly bounded by Lemma~\ref{counts}.

\begin{lemma}[Normalization]\label{compact}
After translation of each indexed configuration we have
\begin{equation}\label{norm}
 F_\G*\psi=0,\qquad \gamma_j=j+b_j,\qquad |b_j|\le D
\end{equation}
for one constant $D$. The closure $\mathcal X$ of all resulting sequences $(b_j)_{j\in\Z}$ and their bilateral shifts in $[-D,D]^\Z$ is a compact metrizable space invariant under both shifts. Every member still satisfies \eqref{test}, \eqref{lower} and \eqref{norm} with its associated sites.
\end{lemma}

\begin{proof}
Translating the sites by $s$, with indices unchanged, replaces $F_\G(t)$ by $F_\G(t-s)-s$. Hence $s=c_\G$ works. Replacing $b_j$ by $b_{j+k}$ replaces the sites by $\gamma_{j+k}-k$ and the function by $F_\G(t+k)$, preserving normalization. The other identities are translation invariant.

Compactness and metrizability follow from the countable product. A coordinatewise limit preserves the separation bound. It preserves \eqref{lower} by testing finitely many indices and \eqref{test} by the summable majorant for translates of a Schwartz function at $j+b_j$ on every compact interval of the argument. The step functions converge off the limiting sites and are uniformly bounded. Dominated convergence gives the remaining assertion.
\end{proof}

In particular we do not need a compact topology on the domains $E$. An element of $\mathcal X$ can be used in every analytic step without specifying a domain for it.

\begin{lemma}[Signed interval identity]\label{signed}
Take two elements of $\mathcal X$ with sites $\gamma_j,\gamma'_j$. Put
\[
 d_j=\gamma'_j-\gamma_j,\qquad P=F_\G-F_{\G'}.
\]
Then $P$ is bounded, $\widehat P$ vanishes on $S$ as a distribution, and
\begin{equation}\label{intervals}
 \int P(t)h(t)\dd t
     =\sum_{j\in\Z}\int_{\gamma_j}^{\gamma_j+d_j} h(t)\dd t
     =0
\end{equation}
whenever $h\in\Scl(\R)$ and $\supp\widehat h\Subset S$.
\end{lemma}

\begin{proof}
For any such $g$, $(P*g)'=0$ by \eqref{test}. Its constant value is unchanged on smoothing by $\psi$, whereas $(P*\psi)*g=0$ by \eqref{norm}. Absolute integrability of the two kernels and boundedness of $P$ justify associativity. Thus $P*g=0$. Reflection and evaluation at zero give the last equality in \eqref{intervals}. Using inverse transforms of smooth functions supported in $S$ also gives the asserted distributional vanishing.

Pointwise away from sites the difference of the two indices immediately to the left of $t$ is
\[
 \sum_{j\in\Z}
 \big(\one_{\gamma_j\le t}-\one_{\gamma'_j\le t}\big).
\]
Only $|j-t|\le D$ can contribute. This formula gives the first equality and absolute summability for any integrable $h$.
\end{proof}

The normalization removes the constant at frequency zero. Discarding it solely from the identity for the derivative would lose a degree of freedom, as can already be seen by comparing $\Z$ and $\Z+\alpha$ for small $\alpha$.

\section{Interpolation within the test region}\label{sec:interp}

The next lemma is a localized inversion argument. For general results about decay of inverses see Gr\"ochenig and Klotz \cite{GK}. In the present setting we can prove all the bounds by differentiating one family of matrices.

\begin{lemma}[Cardinal tests]\label{card}
For every member of $\mathcal X$ there are Schwartz functions $h_i$, $i\in\Z$, such that
\begin{align}
 h_i(\gamma_j)&=\one_{i=j},&
 \supp\widehat h_i&\subset\supp\rho,\label{cardinal}\\
 |h_i^{(s)}(t)|&\le C_{r,s}(1+|t-\gamma_i|)^{-r}
 &&(r,s\ge0).\label{rapid}
\end{align}
The constants for integer $r,s$ are independent of the member and the center $i$.
\end{lemma}
\begin{proof}
Let $G=\check\rho$. The matrix $M_{jk}=G(\gamma_j-\gamma_k)$ is real symmetric. For every integer $r\ge0$ we have
\begin{equation}\label{off}
 |M_{jk}|\le C_r(1+|j-k|)^{-r}
\end{equation}
by the Schwartz bounds and \eqref{norm}. It defines a bounded self-adjoint operator on $\ell^2(\Z)$ by absolute row and column sums. The form in \eqref{lower} is precisely its quadratic form. Consequently $M\ge bI$ and $M^{-1}$ exists with norm at most $1/b$. Indeed the range is closed by the norm lower bound and dense by self-adjointness and trivial kernel.

Write $U(u)$ for the diagonal unitary with entries $e(ju)$. We claim $M(u)=U(u)MU(u)^*$ is smooth in operator norm. This does not require norm continuity of $U$ itself. Write $M^{[l]}$ for the matrix retaining just the diagonal $j-k=l$. Its norm is at most $C_r(1+|l|)^{-r}$. The series
\[
 M(u)=\sum_{l\in\Z}e(lu)M^{[l]}
\]
converges in norm with every fixed number of derivatives by taking $r$ large. The inverse family has the same smoothness by the inverse differentiation formula
\[
 (M(u)^{-1})'=-M(u)^{-1}M'(u)M(u)^{-1}.
\]
Iterating this identity bounds every derivative uniformly. On taking entries, the $r$th derivative of the inverse has entries
\[
 (2\pi i(j-k))^r e((j-k)u)(M^{-1})_{jk}.
\]
Together with the inverse norm bound this gives \eqref{off} also for $M^{-1}$.

Define
\[
 h_i(t)=\sum_{k\in\Z} (M^{-1})_{ki}G(t-\gamma_k).
\]
At $\gamma_j$ this is the $(j,i)$ entry of $MM^{-1}$. To justify the remaining claims, use
\[
 1+|t-\gamma_i|
 \le (1+|t-\gamma_k|)(1+2D+|k-i|).
\]
After $s$ differentiations and multiplication by $(1+|t-\gamma_i|)^r$, the summands are bounded by $C_{r,s}(1+|k-i|)^{-2}$. This proves convergence in the Schwartz topology for each center, the asserted uniform estimates and preservation of Fourier support.
\end{proof}

The interpolation values in \eqref{cardinal} are exact. To use them on a half-line we need an additional estimate on one remote part of the test. A fixed compactly supported Fourier transform cannot furnish exponential spatial decay in both directions for a nonzero test. We will instead impose an exponential bound that depends on the distance of the center from the origin.

\begin{lemma}[Localization with fixed Fourier cost]\label{power}
There are tests $H_i$ for positive integers $i$ which have the cardinal values in \eqref{cardinal}, have Fourier support in a single compact subset of $S$ and satisfy \eqref{rapid} for $s=0,1$. In addition, for $|t-\gamma_i|\ge i/8$,
\begin{equation}\label{remote}
 |H_i(t)|\le e^{-c i}|h_i(t)|
\end{equation}
with fixed $c>0$.
\end{lemma}
\begin{proof}
Choose $\eta>0$ so small that
\[
 \supp\rho+[-2\eta,2\eta]\subset S .
\]
Take an even nonnegative smooth density of mass one supported in $[-\eta,\eta]$ and positive on an interval. Its Fourier transform $w$ satisfies
\[
 w(0)=1,\qquad |w|\le1,\qquad
 \sup_{|u|\ge 1/8}|w(u)|<1 .
\]
For the strict bound, equality of the modulus to one would force a constant phase on an interval, which requires $u=0$. Decay at infinity gives uniformity. Set
\begin{equation}\label{multiplier}
 H_i(t)=h_i(t)\,w\big((t-\gamma_i)/i\big)^{2i}.
\end{equation}
Each factor $w$ costs a Fourier interval of radius $\eta/i$, so the total enlargement has radius at most $2\eta$. The derivative of the multiplier is bounded by $2\|w'\|_\infty$. The cardinal values follow from $w(0)=1$ and the zeros of $h_i$. The strict bound gives \eqref{remote}.
\end{proof}

\section{Rigidity on a half-line}\label{sec:uniqueness}
For the two sequences in Lemma~\ref{signed} put
\[
 R_n=\sup_{j\ge n}|d_j| .
\]
The following estimate requires no smallness of $R_0$.

\begin{prop}\label{quadratic}
There exist positive $C_1,C_2,c$ and an integer $n_0$ independent of the two sequences such that
\begin{equation}\label{iteration}
 R_n\le C_1 R_{\lfloor 3n/4\rfloor}^2+C_2 e^{-cn}
 \qquad(n\ge n_0).
\end{equation}
\end{prop}

\begin{proof}
Use the tests \eqref{multiplier} constructed for the first sequence. By \eqref{intervals},
\begin{equation}\label{split}
 0=\sum_{j<\lfloor3i/4\rfloor}\int_{\gamma_j}^{\gamma'_j} H_i(t)\dd t
  +\sum_{j\ge\lfloor3i/4\rfloor}\int_{\gamma_j}^{\gamma'_j}H_i(t)\dd t.
\end{equation}
For every point between the endpoints of the $j$th interval, $|t-j|\le D$. If $j<\lfloor3i/4\rfloor$, then $\gamma_i-t\ge i/4-2D\ge i/8$ for large $i$. Each $t$ lies in at most $2D+2$ of the unoriented intervals. Hence the absolute sum of the early integrals is at most
\[
 (2D+2)e^{-ci}\int_\R|h_i(t)|\dd t\le C e^{-ci}.
\]
For every later $j$, the fundamental theorem of calculus and Lemma~\ref{power} give
\[
 \left|\int_{\gamma_j}^{\gamma'_j} H_i(t)\dd t-d_j\one_{i=j}\right|
 \le C(1+|i-j|)^{-2}|d_j|^2 .
\]
Here the weight follows from $|i-j|\le |t-\gamma_i|+2D$ on the segment. This estimate includes $j=i$ and holds with either sign of $d_j$. Summing with the summable weights and using \eqref{split} bounds $|d_i|$ by the right side of \eqref{iteration} at $n=i$. Both terms there are nonincreasing in $i$. Take the supremum over $i\ge n$.
\end{proof}

\begin{lemma}\label{exp}
There is $\eps>0$ such that if $R_0\le\eps$, then $R_n=O(e^{-\beta n})$ for some $\beta>0$.
\end{lemma}
\begin{proof}
Choose $\eps<1/(2C_1)$. The limit $r$ of $R_n$ satisfies $r\le C_1r^2$ and $r\le\eps$, so $r=0$. Choose $a>0$ with $C_1a<1/4$, and take $n_1\ge\max(4,n_0)$ such that
\[
 R_{n_1}<a/2,\qquad C_2e^{-cn_1/2}\le a/2.
\]
Choose $0<\beta\le c/2$ so small that $e^{-2\beta n_1}\ge1/2$. Then $R_n\le a e^{-\beta n}$ on $[n_1,2n_1]$. For $n>2n_1$ we have $n_1\le\lfloor3n/4\rfloor<n$ and $2\lfloor3n/4\rfloor\ge n$. The induction step in \eqref{iteration} gives
\[
 R_n\le C_1 a^2 e^{-\beta n}+(a/2)e^{-\beta n}
       \le a e^{-\beta n} .
\]
\end{proof}

\begin{lemma}[One-sided uniqueness]\label{unique}
Suppose $P$ is bounded, $\widehat P$ vanishes on a nonempty open interval and
\[
 \int_0^\infty |P(t)| e^{\alpha t}\dd t<\infty
\]
for some $\alpha>0$. Then $P=0$ almost everywhere.
\end{lemma}

\begin{proof}
The function
\[
 L(z)=\int_\R \frac{P(t)}{1+t^2}e(-zt)\dd t
\]
is continuous up to the real axis and holomorphic on $0<\Im z<\alpha/(2\pi)$. The sign of the imaginary part gives decay on the negative half-line. In the sense of distributions on the real axis
\[
 \widehat P=L-\frac{1}{4\pi^2}L''.
\]
Throughout the gap, $L$ therefore agrees with $c_1 e^{2\pi x}+c_2 e^{-2\pi x}$. For example, factor the differential operator into first-order operators and apply twice the fact that a distribution with zero derivative is constant. Continuity gives agreement at every point of the interval.

Subtract the same entire combination in the upper strip. The difference has continuous zero boundary values on the gap. Schwarz reflection across any smaller open interval followed by the identity theorem gives equality throughout the strip and then everywhere on its real boundary. Since $P/(1+t^2)$ is integrable, $L$ tends to zero at both real ends. Both coefficients vanish. Fourier uniqueness proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{abstract}]
For $R_0\le\eps$ the exponential bound of Lemma~\ref{exp} implies the hypothesis of Lemma~\ref{unique} for the function in Lemma~\ref{signed}. Indeed each interval meets the positive half-line only if $j\ge-D$, and its contribution is bounded by $|d_j|e^{\alpha(j+D)}$. Choose $0<\alpha<\beta$. The gap follows from the common tests, so the step functions agree almost everywhere. By right continuity they agree everywhere. Both the sites and their integer indices are determined by the jumps and levels of $F_\G(t)+t$. Thus the two sequences agree.

This is positive expansivity of the invertible shift on the compact space $\mathcal X$. We include the finite-space argument, cf.\ Richeson and Wiseman \cite{RW}. There exists an integer $m$ such that
\[
 \max_{0\le j\le m}|b_j-b'_j|\le\eps
       \ \Longrightarrow\ |b_{-1}-b'_{-1}|\le\eps .
\]
If not, take limits of violating pairs along $m\to\infty$. Their difference is at most $\eps$ everywhere on the right but at least $\eps$ at $-1$, a contradiction.

For any finite set of distinct members of $\mathcal X$, take $T$ large enough that each pair differs by more than $\eps$ somewhere in $[0,T]$. If a pair were within $\eps$ throughout $[T,T+m]$, shifting and applying the implication backwards would contradict this choice. The blocks on $[T,T+m]$ thus form an $\eps$-separated set in the fixed cube $[-D,D]^{m+1}$ in supremum norm. Its packing number bounds the original cardinality independently of $T$. This proves finiteness of $\mathcal X$.

The shift is a permutation of this finite set. If its order is $N$, every indexed list satisfies $\gamma_{i+N}=\gamma_i+N$. Undoing translations preserves this equality and proves both conclusions.
\end{proof}

\section{Tilings under perturbation of the tile}\label{sec:tiles}

A uniform lower bound requires control of the Fourier tail against an arbitrary exponential sum. Smallness of the ordinary $L^2$ tail alone would not give that control. We isolate two elementary estimates before using disjointness.

\begin{lemma}\label{unit}
Suppose the set of sites $\G$ has separation at least $\sigma>0$ and set $P_a(\xi)=\sum_{\gamma\in\G}a_\gamma e(\gamma\xi)$ for a finite coefficient list. Then
\begin{align}
 \sup_{y\in\R}\int_y^{y+1}|P_a(\xi)|^2\dd\xi
 &\le C_\sigma\|a\|_2^2,\label{unitupper}\\
 \sum_{k\in\Z}\sup_{\xi\in[k,k+1]}|\widehat v(\xi)|^2
 &\le 2\|v\|_2^2+8\pi^2\|xv\|_2^2\label{sobolev}
\end{align}
when $v$ is square integrable and has bounded support. In particular, for a function supported on $[-R,R]$,
\begin{equation}\label{boundedpiece}
 \int|\widehat v|^2|P_a|^2\le C_{\sigma,R}\|v\|_2^2\|a\|_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
Majorize $\one_{[0,1]}$ by a nonnegative smooth compactly supported function and translate it by $y$. The resulting Gram entries in absolute value are bounded by $C(1+|\gamma-\gamma'|)^{-2}$, independently of $y$. Separation bounds the absolute row and column sums. The inequality $2|uv|\le |u|^2+|v|^2$ gives \eqref{unitupper}.

On a unit interval $I$ take a point at which $|\widehat v|$ does not exceed its $L^2(I)$ norm. The fundamental theorem of calculus bounds the supremum by that norm plus $\|(\widehat v)'\|_{L^2(I)}$. Square, sum and use Plancherel on $v$ and $-2\pi i xv$. Multiplication of the two estimates gives the last assertion.
\end{proof}

\begin{lemma}\label{packing}
If the translates of $E$ at the sites of $\G$ are pairwise disjoint up to null sets, then for every measurable $U\subset E$ of finite measure
\begin{equation}\label{pack}
 \int |\widehat{\one_U}(\xi)|^2 |P_a(\xi)|^2\dd\xi
     =|U|\|a\|_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
The inverse transform of the product before squaring is $\sum a_\gamma\one_U(\cdot+\gamma)$. These translates are disjoint because $q_U(\gamma'-\gamma)=q_U(\gamma-\gamma')=0$ for distinct sites. Apply Plancherel.
\end{proof}

\begin{prop}\label{tilewindow}
Fix $|B|=1$. For some $\delta>0$ the translation sets of all unit-measure tiles $E$ with $|E\triangle B|<\delta$ have a common test region and a uniform lower bound inside it.
\end{prop}

\begin{proof}
First require $\delta<1/8$. By continuity $q_B>1/2$ in an interval around zero. By \eqref{overlap}, $q_E$ is positive there. Thus the translation sets have some fixed separation $\sigma$ by disjointness. For the rest of the proof take $\|a\|_2=1$.

Choose $R$ so that $K=B\cap[-R,R]$ has $|B\setminus K|<1/128$. The exact decomposition
\[
 \one_E=\one_K-\one_{K\setminus E}+\one_{E\setminus K}
\]
distinguishes two kinds of small errors. The last term is a subset of the \emph{moving} tile. By \eqref{pack} its transform times $P_a$ has squared norm at most $1/128+\delta$. The middle term may fail to pack with the sites under consideration. Instead it has bounded support, and by \eqref{boundedpiece} its squared cost is at most $C_{\sigma,R}\delta$. After fixing $R$ reduce $\delta$ so that the two norms are each at most $1/8$.

For the fixed first term use \eqref{unitupper} and the summability in \eqref{sobolev} to choose an integer $L\ge1$ for which
\[
 \left\|\one_{\R\setminus[-L,L]}\widehat{\one_K}P_a\right\|_2\le 1/8
\]
uniformly. The corresponding norm for $E$ is at most $3/8$. The total squared norm for $E$ is one by \eqref{pack}.

On $[-L,L]$ choose $0<\eta<1/4$ so small that $2LC_\sigma(2\eta)^2<1/4$. For $\delta<\eta/4$ the inequality
\[
 \|\widehat{\one_E}-\widehat{\one_B}\|_\infty\le\delta
\]
shows that the region $|\widehat{\one_B}|<\eta$ in this interval costs at most $1/4$ in squared norm. Consequently the fixed compact set
\[
 K_0=[-L,L]\cap\{|\widehat{\one_B}|\ge\eta\}
\]
carries more than half the squared norm. It is contained in
$S=\{|\widehat{\one_B}|>\eta/2\}$, and $\widehat{\one_E}$ does not vanish anywhere on $S$. As $|\widehat{\one_E}|\le1$, a smooth even nonnegative majorant of $\one_{K_0}$ compactly supported in $S$ satisfies \eqref{lower} with $b=1/2$. Lemma~\ref{division} with $f=q_E$ supplies the common tests.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}, tiling part]
Proposition~\ref{tilewindow} and Theorem~\ref{abstract} give a finite list of translation patterns, with common integer period. Translation of the sites leaves the tiling property unchanged. Suppose a fixed representative $T$ occurs for $E_j$ with $|E_j\triangle B|\to0$. On each bounded interval $I$,
\begin{align*}
 \int_I\sum_{t\in T}|\one_{E_j}(x-t)-\one_B(x-t)|\dd x
 &\le |E_j\triangle B|\sup_y \#(T\cap(I-y)).
\end{align*}
The right side tends to zero. Thus $\one_B*\mu_T=1$ almost everywhere. Each of the finitely many patterns not working for $B$ is therefore absent on some neighborhood. Take the intersection of these neighborhoods.
\end{proof}

\begin{cor}\label{compacttiles}
On a compact collection of measure-one sets in the measure metric there are only finitely many possible level-one translation patterns. On arbitrary finite positive measure sets the same conclusion holds locally after dividing the translation set by the measure.
\end{cor}
\begin{proof}
Use a finite subcover for the first assertion. For the second, the map $E\mapsto E/|E|$ is continuous at every set of positive finite measure. Indeed if $E_j\to B$, dilating both $E_j$ and $B$ by $1/|E_j|$ multiplies their distance by a bounded factor. The dilates of $B$ converge to $B/|B|$ by strong continuity of positive dilations on $L^1$, proved first on continuous compactly supported functions and then by density.
\end{proof}

\section{Tight frames below redundancy two}\label{sec:frames}

We verify the hypotheses of the finiteness principle on finitely many subfamilies. At the end we show that the resulting normalized lists already occur on the reference domain.

\subsection{A common compact set of differences}
Choose $b$ with $M/2<b<|B|$. Take $\delta<|B|-b$. For $|B\setminus E|<\delta$ any frame with $A\le M$ has
\[
 b<|E|\le A\le M.
\]
If the interval of possible bounds is empty, there is nothing to prove. Fix a compact set $K\subset B$ consisting of density points of $B$ with $|K|>b$, using the Lebesgue density theorem and inner regularity. Set
\[
 U=K\cap E,\qquad V=B\cap E,\qquad \kappa=|U|.
\]
By decreasing $\delta$ we have $\kappa\ge b$.

For $x,y\in K$, the sets $B$ and $B+(x-y)$ each occupy more than half of a sufficiently small interval centered at $x$. Hence $q_B(x-y)>0$. By compactness $q_B$ has a positive lower bound on a neighborhood of $K-K$. As $|B\triangle V|<\delta$, \eqref{overlap} implies, on reducing $\delta$ further, that there is a fixed symmetric open neighborhood $W$ of $K-K$ on which $q_V>0$ for every admissible $E$.

At each $A_0\in[b,M]$ take a symmetric compact neighborhood $L$ of $(K-K)/A_0$ and a bounded symmetric open set $S$ with
\[
 (K-K)/A_0\subset\operatorname{int} L,\qquad
 L\subset S,\qquad A_0\overline S\subset W .
\]
For $A$ near $A_0$ the inclusions $(K-K)/A\subset L$ and $AS\subset W$ still hold. Cover $[b,M]$ by finitely many such neighborhoods of bounds. We use one at a time.

\subsection{Why the constant is two}
For an occurrence $\lambda_i$ test \eqref{frame} with $\one_U e_{\lambda_i}$. This gives
\begin{equation}\label{rows}
 \sum_j |\widehat{\one_U}(\lambda_i-\lambda_j)|^2=A\kappa .
\end{equation}
The contribution of the occurrence itself is $\kappa^2$. Since
\[
 2\kappa^2-A\kappa\ge b(2b-M)>0,
\]
a second occurrence at that frequency is impossible. There is even uniform separation. The inequality
\[
 |\widehat{\one_U}(h)-\kappa|\le 2\pi |h|\int_K|x|\dd x
\]
shows that for sufficiently small $|h|$ a second term would already exceed the entire remaining allowance in \eqref{rows}. Since $A\ge b$ this also separates the normalized sites $A\lambda_i$.

Take a smooth even nonnegative $\rho$ supported compactly inside $S$ and at least $M$ on $L$. Then $\rho(\xi)\ge q_U(A\xi)$ since the latter vanishes off $L$ and is at most $\kappa\le M$. The Gram matrix of this latter weight on $\G=A\La$ is
\[
 C_{ij}=A^{-1}|\widehat{\one_U}(\lambda_i-\lambda_j)|^2 .
\]
Its row sums are $\kappa$, its diagonal is $\kappa^2/A$, and its entries are nonnegative real numbers. Thus for any finite list
\begin{align}
 \sum_{i,j}\bar a_i C_{ij}a_j
 &\ge \sum_i\left(C_{ii}-\sum_{j\ne i} C_{ij}\right)|a_i|^2 \notag\\
 &\ge b(2b/M-1)\sum_i |a_i|^2.\label{dd}
\end{align}
For the last inequality use $\kappa\ge b$ in both positive factors of $\kappa(2\kappa/A-1)$. This proves \eqref{lower} in each of the finitely many regions. The common tests follow from \eqref{normalized}--\eqref{fscale} applied to $V$ and Lemma~\ref{division}.

Notice the different roles of the two restrictions. The small compact piece $U$ creates a Gram matrix whose Fourier weight is supported away from the boundary of the test region. The larger subset $V$ gives an equation valid throughout that region. Using only $U$ could leave no margin for the multiplier in Lemma~\ref{power}.

Theorem~\ref{abstract} now gives finitely many patterns in each neighborhood of bounds. Taking their union and a common multiple of the periods gives the finiteness and periodicity assertions in Theorem~\ref{family}.

\subsection{The exact set of admissible scales}
Let
\[
 \G=\{\gamma_1,\ldots,\gamma_N\}+N\Z,\qquad
 z_i=e(\gamma_i/N)
\]
where the representatives are distinct modulo $N$. For $A>0$ put $h=A/N$. The frequencies in $\G/A$ have the form $\gamma_i/A+k/h$.

\begin{prop}\label{fibres}
For any measurable $E$ of finite positive measure, $\G/A$ satisfies \eqref{frame} at bound $A$ if and only if
\begin{equation}\label{scales}
 q_E(kh)=0\quad\text{whenever}\quad
 k\in\Z\setminus\{0\},\quad \sum_{i=1}^N z_i^k\ne0.
\end{equation}
\end{prop}
\begin{proof}
For $0\le x<h$ put $J_x=\{j\in\Z:x+jh\in E\}$. Then
\[
 \int_0^h\#J_x\dd x=|E|,
\]
so the fibres are finite almost everywhere, even when there is no common bound on their diameters. For $u$ supported in a bounded part of $E$, Parseval on $[0,h)$ turns the left side of \eqref{frame} into
\begin{equation}\label{fiberformula}
 h\sum_{i=1}^N\int_0^h
 \left|\sum_{j\in J_x}u(x+jh)\bar z_i^{\,j}\right|^2\dd x .
\end{equation}
Indeed the factor $e(-\gamma_i x/A)$ is common to the inner sum and has modulus one. The factor $h$ comes from the squared norm of the interval exponentials. The right side of \eqref{frame} is
\[
 Nh\int_0^h\sum_{j\in J_x}|u(x+jh)|^2\dd x.
\]
Thus the necessary and sufficient condition is mutual orthogonality of the columns $(z_i^j)_{i=1}^N$ for $j\in J_x$ almost everywhere. Necessity can be tested on any fixed pair of integers over the measurable part where both occur, first with entries $1,1$ and then with $1,i$ where $i$ denotes the imaginary unit. There are countably many pairs. Sufficiency extends by density since every individual coefficient is continuous on $L^2(E)$.

Finally,
\[
 q_E(kh)=\int_0^h\#\{j\in J_x:j+k\in J_x\}\dd x .
\]
This proves the equivalence.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{family}]
For each of the finitely many normalized patterns that occurs for arbitrarily small $\delta$, choose a sequence $E_j$ with $|B\setminus E_j|\to0$ and $A_j\to A_*\in[b,M]$ on a subsequence. Translation of a frequency list amounts to modulation of the argument in \eqref{frame}. Thus we can use the same representative $\G$ in every test. For each $k$ requiring a zero in \eqref{scales},
\[
 0\le q_B(kA_j/N)\le 2|B\setminus E_j|
\]
by \eqref{oneside}. Continuity gives all the required zeros at $A_*$. Hence $\G/A_*$ works on $B$. Shrink $\delta$ to exclude all other patterns. Taking $E=B$ gives the opposite inclusion.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
Take $M=1$ for the spectral assertion on unit-measure sets. The limiting bound on $B$ must now equal one. The characterization of equality following \eqref{frame} gives a spectrum. Take a common multiple of the periods for tilings and spectra.
\end{proof}

\begin{cor}\label{gapredundancy}
For any $B$ of finite positive measure, the set of attainable bounds in $(0,M]$ is compact for $M<2|B|$. If $B$ is nonspectral there is a neighborhood of $B$ in the measure metric and a number $\eta>0$ such that every unit-weight tight frame there has redundancy at least $1+\eta$.
\end{cor}
\begin{proof}
Compactness follows from the finite list and the closed tests \eqref{scales} on $[|B|,M]$. For the second assertion, a violating sequence would have $E_j\to B$ and $A_j\to|B|$. Apply Theorem~\ref{family} with $M=3|B|/2$. A constant normalized pattern on a subsequence and the proof with \eqref{oneside} give a spectrum on $B$.
\end{proof}

\section{Finite phase equations and rationality}

The normalized frequency lists in Theorem~\ref{family} have additional arithmetic structure. We give a finite rigidity statement that does not require these lists to arise from a measurable domain.

\begin{theorem}\label{phase}
Let $N\ge1$ and let $J\subset\Z$ be finite with $m=\#J>N/2$. Up to simultaneous rotation, there are only finitely many tuples $(z_1,\ldots,z_N)$ on the unit circle for which the columns
\[
 (z_i^j)_{1\le i\le N},\qquad j\in J,
\]
are orthogonal. When normalized by $z_1=1$ they have algebraic coordinates. The complex Laurent equations for orthogonality have trivial tangent space at every such normalized solution.
\end{theorem}

\begin{proof}
The case $m>N$ is impossible, so assume $m\le N$. The equations at a unit-circle solution are
\begin{equation}\label{powersums}
 \sum_{i=1}^N z_i^k=0\qquad(k\in (J-J)\setminus\{0\}).
\end{equation}
We regard them as equations on $(\C^\times)^N$, including both signs of the exponents. A logarithmic tangent vector $v$ satisfies $v_1=0$ and
\[
 \sum_i v_i z_i^k=0\qquad(0\ne k\in J-J)
\]
after dividing the derivative by $k$. Put $w_i=v_i-N^{-1}\sum_l v_l$. By \eqref{powersums} the same equations hold for $w$, now including $k=0$.

Write $V_{ij}=N^{-1/2}z_i^j$ for $j\in J$. The columns are orthonormal. The equations for $w$ give
\[
 V^* \operatorname{diag}(w)V=0.
\]
For the projection $P=VV^*$ this implies
\[
 \sum_i |P_{hi}|^2 w_i=0\qquad(1\le h\le N)
\]
by taking the diagonal of $P\operatorname{diag}(w)P$. Every diagonal entry of $P$ equals $a=m/N$. The diagonal coefficient in the last system is $a^2$, whereas the sum of all other coefficients in that row is $a-a^2$, since $P^2=P$. If $|w_h|$ is maximal then
\[
 a^2|w_h|\le (a-a^2)|w_h|.
\]
Since $a>1/2$, this forces $w=0$. The normalization $v_1=0$ now gives $v=0$.

Full column rank of the derivative lets us select a square nonsingular subsystem after fixing $z_1=1$. The complex inverse function theorem gives isolation. The set of normalized unit-circle solutions is closed in a compact torus, hence finite.

For algebraicity, suppose a coordinate $z_i$ were transcendental. Include it in a transcendence basis of the field generated by the coordinates over $\Q$. Differentiate with respect to that basis element, annihilating the others. The derivation extends to the finite algebraic extension generated by the coordinates, since the minimal polynomials are separable in characteristic zero. Explicitly an algebraic element $u$ with minimal polynomial $p$ must be assigned derivative $-(\partial p)(u)/p'(u)$, where $\partial p$ differentiates only the coefficients. This assignment descends to the quotient by $p$ by the product rule. Differentiating \eqref{powersums} yields a nonzero logarithmic tangent vector, a contradiction.
\end{proof}

\begin{remark}[A quantitative form]
If $V$ is as above and $w$ is arbitrary, the same maximal-entry argument gives
\[
 \|V^*\operatorname{diag}(w)V\|_{\mathrm{op}}
       \ge a(2a-1)\|w\|_\infty .
\]
Indeed multiplication by $V$ and $V^*$ cannot increase the operator norm, and the diagonal of the resulting matrix detects a largest coordinate with at least this factor. At $m=N/2$ this bound degenerates. Taking $N=2$ and $J=\{0\}$ shows directly that one cannot retain isolation at equality.
\end{remark}

\begin{cor}\label{phaseframe}
Let $A<2|E|$ in \eqref{frame}. For a period $N$ of $A\La$ as in Theorem~\ref{family}, after translation the phases $e(\gamma_i/N)$ of its representatives are algebraic. If $|E|=1$, $\La$ is a spectrum and $0\in\La$, the finite rationality theorem of Fu and Song \cite[Theorem 1.2]{FS} gives $\La\subset\Q$.
\end{cor}
\begin{proof}
In Proposition~\ref{fibres} the mean fibre size with respect to normalized measure on $[0,h)$ is $N|E|/A>N/2$. Hence some finite set $J$ of more than $N/2$ integers occurs as a fibre with positive measure, since there are only countably many finite subsets of $\Z$. Apply Theorem~\ref{phase}.

For a spectrum with measure one, $A=1$. Every fibre with the orthogonality property has at most $N$ members and the mean is $N$, so almost every fibre has size exactly $N$. The square Fourier matrix gives a finite spectral pair consisting of a set of integers and the phases $\gamma_i/N\bmod1$. With zero among the frequencies the cited finite theorem makes these phases rational modulo one in additive notation. This gives the assertion for the entire spectrum.
\end{proof}

The last assertion uses a recent arithmetic input. Neither the periodicity theorem nor Theorem~\ref{universal} uses it. Algebraic numbers on the unit circle need not be roots of unity, and the tangent argument alone makes no such claim.

\begin{cor}\label{commensurate}
For each $B$ of measure one, in a sufficiently small measure neighborhood there is a common denominator $Q$ such that all differences of frequencies of every spectrum of a measure-one member belong to $Q^{-1}\Z$, subject to the same finite rationality theorem.
\end{cor}
\begin{proof}
Translate a representative of each of the finitely many spectral patterns in Theorem~\ref{main} to contain zero. Clear denominators for its representatives in one period, then take a common multiple over the finite list.
\end{proof}

\section{From a translation set to a finite cyclic problem}

We turn to Theorem~\ref{universal}. The following standard dilation argument is a special case of the dilation lemma for measurable tilings of Greb\'ik, Greenfeld, Rozho\v n and Tao \cite{GGRT}. We include the proof because it gives rationality without any boundedness assumption on the tile or any arithmetic assertion about spectra.

\begin{lemma}\label{circle}
Let $T$ tile with at least one set of measure one. Then every tile of finite measure for $T$ has measure one. After translating $T$ there are positive integers $m,N$, with $m\mid N$, and a set $B_0\subset\{0,\ldots,N-1\}$ of size $m$ such that
\[
 T=d(B_0+N\Z),\qquad d=m/N .
\]
\end{lemma}

\begin{proof}
By Theorem~\ref{main} write $T=F+m\Z$ with $m$ representatives modulo $m$. Translate $T$ to include zero in $F$. For any tile $E$ of finite measure let
\[
 u(x)=\sum_{j\in\Z}\one_E(x+mj)
\]
on the circle $\R/m\Z$ with measure of total mass $m$. Then $\sum_{t\in F}u(x-t)=1$ almost everywhere. Integration gives $m|E|=m$. Since $u$ is nonnegative and integer-valued, it is an indicator almost everywhere.

Write $\tau_t u(x)=u(x-t)$ and $P=\sum_{t\in F}\tau_t$. For any prime $\ell>m$, the multinomial identity modulo $\ell$ applied to integer-valued functions gives
\[
 \sum_{t\in F}\tau_{\ell t}u
 \equiv P^\ell u=m^{\ell-1}\equiv1\pmod{\ell}.
\]
The left side takes values from zero to $m$, so equals one. This reasoning allows repetitions and therefore applies again to the dilated list. It follows that every positive integer $r\equiv1\bmod m!$ gives a tiling by $rF$, since every prime factor exceeds $m$.

If some $t/m$ were irrational, the positive progression $(1+jm!)t$ would come arbitrarily close to zero modulo $m$. The copies at zero and at this point have to be disjoint. On the other hand, translation continuity of $u$ in $L^1$ gives overlap tending to $\int u=1$. This is impossible. All residues in $F$ are thus rational multiples of $m$. Choose $N$ clearing these denominators, increasing it by a factor of $m$ if needed. The stated representation follows.
\end{proof}

In particular the translation pattern conclusion of Corollary~\ref{commensurate} holds for differences in any tiling set \emph{without} the finite rationality input. We can use a common denominator in a neighborhood by Theorem~\ref{main}.

\begin{lemma}\label{fibretile}
In the notation of Lemma~\ref{circle}, let $E$ be any tile for $T$. For almost every $x\in[0,d)$ the set
\[
 A_x=\{j\in\Z:x+dj\in E\}
\]
projects injectively into $C_N=\Z/N\Z$ and its image $\overline A_x$ satisfies
\[
 \overline A_x\oplus B_0=C_N,
\]
where $\oplus$ denotes unique representation as a sum.
\end{lemma}
\begin{proof}
Impose the tiling identity at $x+dk$ simultaneously for every $k\in\Z$, discarding the countable union of exceptional null sets. It says that every $k$ has exactly one representation
\[
 k=j+b+Nl,\qquad j\in A_x,\ b\in B_0,\ l\in\Z.
\]
Two distinct $j$ equal modulo $N$ would violate uniqueness. Reduction gives the asserted factorization and $\#A_x=N/m$.
\end{proof}

Although every such fibre has the same cardinality, the integer representatives of its elements may be arbitrarily far apart. The finite operation we need must be insensitive to these choices. Also the frequency labels must depend on $B_0$ alone, rather than on an individual complement.

\section{Mixed zeros of cyclic tiles and a universal spectrum}

For a subset $A\subset C_N$ a \emph{zero order} is a divisor $s>1$ of $N$ for which the sum of a character of order $s$ on $A$ vanishes. This holds for every character of that order by Galois conjugacy. We call the prime-power zero orders primary. The following is the cyclic form of condition (T2) of Coven and Meyerowitz \cite{CM}. We provide the reduction and proof to make all finite dependencies explicit.

\begin{theorem}[Mixed zeros {\cite{Hu,Pra}}]\label{T2}
If $A\oplus B_0=C_N$, any product of a nonempty selection of primary zero orders of $A$ at pairwise distinct primes is a zero order of $A$. The same holds for $B_0$.
\end{theorem}

\begin{proof}
We give a Chinese remainder version of the stripe argument of Prajapati \cite[Sections 3--6]{Pra}. Temporarily write $B$ for $B_0$. For each prime $p\mid N$, the orders
\[
 p,p^2,\ldots,p^{v_p(N)}
\]
are partitioned between the zero orders of $A$ and $B$. Indeed, by Fourier transformation of the factorization each occurs at least once. For either side the product of the corresponding distinct cyclotomic polynomials divides its integer mask polynomial. Since $\Phi_{p^j}(1)=p$, the number on the side $A$ is at most $v_p(\#A)$, and likewise for $B$. The equality $\#A\#B=N$ leaves room neither for overlap nor for a missing order.

We argue by induction on $N$, the assertion for $N=1$ being empty. Choose $p\mid N$ and exchange the two sides if necessary to make $p$ a zero order of $B$. Write
\[
 C_N=C_{p^e}\times G,\qquad p\nmid\#G,\qquad H=C_{p^{e-1}}\times G .
\]
The slices $A_i,B_j\subset H$, $0\le i,j<p$, have the convention that $(x,g)\in A_i$ corresponds to $(i+px,g)\in A$. All $B_j$ have equal positive sizes by the zero at order $p$. The sizes of the $A_i$ are not all equal. Both statements follow from the minimal polynomial $1+X+\cdots+X^{p-1}$.

Use counting measure convolution on the finite groups. Set
\[
 F_{ij}=\one_{A_i}*\one_{B_j}\quad\text{on }H.
\]
These functions are zero or one by uniqueness for the original pair. We first claim that they depend only on $g\in G$. Consider a character of $H$ with a nontrivial first component, represented by a root of unity $\theta$ of order $p^a$ with $a\ge1$. Let the second component be $\chi$ and put
\[
 u_i=\sum_{(x,g)\in A_i}\theta^x\chi(g),\qquad
 v_j=\sum_{(x,g)\in B_j}\theta^x\chi(g).
\]
Lift $\theta$ to $\zeta$ with $\zeta^p=\theta$. The Fourier identity on $C_N$ gives
\begin{equation}\label{slice}
 \left(\sum_i \zeta^i u_i\right)\left(\sum_j\zeta^j v_j\right)=0 .
\end{equation}
Over the field generated by $\theta$ and the values of $\chi$, the degree of $\zeta$ is $p$, by the cyclotomic degree formula and $p\nmid\#G$. Thus either all $u_i$ or all $v_j$ vanish. Every $F_{ij}$ has zero character sum there, proving the claim.

For $\theta=1$ choose $\zeta$ primitive of order $p$. In \eqref{slice} one of the lists is now constant by the degree $p-1$ minimal polynomial. Consequently $(u_i-u_k)(v_j-v_l)=0$ at every such character. Combining the two cases and inverting Fourier transforms gives
\begin{equation}\label{rect}
 F_{ij}-F_{il}-F_{kj}+F_{kl}=0 .
\end{equation}

For fixed $g$ the binary array $(F_{ij}(g))$ has exactly one entry equal to one on each cyclic diagonal $i+j=c\bmod p$. Indeed a carry into the higher digits just translates the first argument in $H$, where we proved invariance. The original factorization counts one representation. By \eqref{rect}, the difference of any two rows is constant across columns. If two rows differ, one is all ones and the other all zeros, so every row is constant. If all rows coincide, each column is constant. As the total number of ones is $p$, the ones form exactly one row or exactly one column. Thus
\[
 F_{ij}=X_i+Y_j
\]
on $G$, where all $2p$ functions are indicators of disjoint sets partitioning $G$. The choice between a row and a column might at this point depend on $g$.

Commutativity implies $F_{ij}*F_{kl}=F_{il}*F_{kj}$ on $H$. This also holds on $G$, since on lifting the functions the common convolution factor is $p^{e-1}$, cancellable over the integers. Expanding gives
\[
 (X_i-X_k)*(Y_j-Y_l)=0.
\]
Sum over $k,l$ and reduce modulo $p$. With $X=\sum_i X_i$ and $Y=\sum_jY_j$ we obtain $X*Y=0$ in $\mathbb F_p[G]$. Since $X+Y=\one_G$, the convolution square of $X$ is constant and hence so is its $p$th convolution power. In this commutative algebra that power just sends the coefficient at $g$ to $pg$. This is a permutation since $p\nmid\#G$. Thus $X$ is constant modulo $p$, and therefore constant as a binary function. Selection by columns alone would make $\sum_H F_{ij}=\#A_i\#B_j$ independent of $i$, a contradiction. We have proved that $F_{ij}$ is independent of $j$ and for fixed $j$ the $F_{ij}$ partition $H$.

Translate each $A_i$ independently by $(h_i,0)$ in $H$. By invariance of $F_{ij}$ under those translations,
\[
 \left(\sum_i\one_{A_i+(h_i,0)}\right)*\one_{B_j}=\one_H.
\]
Since $B_j$ is nonempty, the sum in parentheses is an indicator. Denote its set by $C_h$. We have
\begin{equation}\label{smaller}
 C_h\oplus B_j=H
\end{equation}
for all $h$ and all $j$.

Every primary zero of $A$ away from $p$ passes to $C_h$ since its character sees only the $G$ coordinate. Each primary zero of $A$ of order $p^t$ has $t\ge2$. The same degree-$p$ argument used in \eqref{slice} applied just to this zero implies that every $A_i$ vanishes at order $p^{t-1}$. Thus $C_h$ does too. These are all primary orders of $C_h$ by the count already proved and $\#C_h=\#A$. By complementation the primary orders of $B_j$ are the orders of $B$ away from $p$, together with the lowered $p$-orders of $B$ after deletion of $p$ itself.

To finish, take a proposed mixed order of $A$. If prime to $p$, induction on $C_0$ gives the result. Otherwise lower its $p$ exponent by one. For a character of the original order, the induced character on $H$ given by $(\zeta^p,\chi)$ has this lowered order, and its first component is nontrivial. By induction on \eqref{smaller}, $C_h$ has zero sum at that character for every $h$. Change only $h_i$ by one. Subtracting the two zero sums shows that the contribution from $A_i$ vanishes. This holds for each slice, so the original sum on $A$ vanishes. For $B$, lower the exponent if present and apply induction on each $B_j$ directly, dropping the $p$ factor when its exponent was one. The only case with trivial remaining order is the known zero at $p$. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{universal}]
Normalize one tile to measure one and use Lemmas~\ref{circle} and \ref{fibretile}. Let $\mathcal J$ consist of the prime powers dividing $N$ which are not zero orders of $B_0$. By the partition proved above these are exactly the primary orders of every complement. Define a subset of $C_N$ by
\[
 L=\left\{\sum_{\ell^s\in\mathcal J}
             u_{\ell,s}\frac{N}{\ell^s}\pmod N:
      u_{\ell,s}\in\{0,\ldots,\ell-1\}\right\}.
\]
For two distinct digit choices consider their difference divided by $N$ in $\Q/\Z$. At each prime where they differ, its primary component has order the largest power with a changed digit. Indeed after clearing this denominator the top digit difference is nonzero modulo the prime. Thus the labels are distinct and $\#L=N/m=1/d$. The order of each nonzero difference is a product as in Theorem~\ref{T2}. Consequently $L$ gives orthogonal character rows on every complement of $B_0$, and by cardinality gives a basis.

Using any representatives for the labels, set
\[
 \La_T=\{l/m+k/d:l\in L,\ k\in\Z\}.
\]
On the fibre $A_x$ of Lemma~\ref{fibretile}, the exponential of frequency $l/m+k/d$ becomes
\[
 e((l/m+k/d)x)\big(e(lj/N)\big)_{j\in A_x}.
\]
The row vectors for $l$ form an orthogonal basis of squared norm $1/d$. For fixed $l$ the scalar factors as $k$ varies form a modulated Fourier basis on $[0,d)$ of squared norm $d$. This proves orthonormality. For completeness, a function orthogonal to all these exponentials has each of its fibre inner products against the finitely many rows zero almost everywhere by completeness on the interval. These inner products are measurable countable sums and belong to $L^2$ by Cauchy--Schwarz and the fixed row norm. The function is therefore zero.

This construction is independent of the particular tile. Its measure is determined by $T$, since after normalization Lemma~\ref{circle} gives measure one for every tile. Undoing the scaling divides the normalized frequencies by the original measure.
\end{proof}

\begin{cor}\label{finitepool}
For any $B$ of measure one there is a finite collection of spectra of $B$ such that every level-one tile of measure one sufficiently close to $B$ has at least one of these spectra. They can all be chosen to contain zero and to lie in a single rational lattice.
\end{cor}
\begin{proof}
Use one universal spectrum for each of the finitely many translation patterns of $B$ and apply Theorem~\ref{main}. The rational lattice follows directly from the construction and finiteness. It does not use \cite{FS}.
\end{proof}

\section{A local criterion at redundancy two}

There is a second source of a positive lower bound in \eqref{lower}. It comes from the impossibility of alternating signs on an odd cycle. We formulate the criterion so that even frame bounds slightly \emph{above} two are included. As in Theorem~\ref{family}, the perturbation need only be small on one side.

\begin{theorem}\label{endpoint}
Let $|B|=1$. Suppose no multiset satisfying \eqref{frame} on $B$ with $A=2$ has a repeated frequency. Then there is $\delta>0$ such that the configurations
\[
 A\La,\qquad |B\setminus E|<\delta,\qquad |A-2|<\delta,
\]
from \eqref{frame} are simple and have only finitely many translation classes. All these classes occur at bound two on $B$. They have a common integer period with as many sites per period as its length.
\end{theorem}

The hypothesis holds vacuously if there are no such frames at all, in which case the conclusion gives a neighborhood of nonexistence. At the other extreme, every spectrum gives a repeated-site frame by doubling. Thus the hypothesis fails for a spectral set. The assertion concerns a property of the domain and does not follow merely from simplicity of one proposed frame.

\begin{lemma}[Limits of restrictions]\label{limits}
Let $V_n\subset B$, $|B\setminus V_n|\to0$ and $A_n\to2$. Suppose $\La_n$ is a frame as in \eqref{frame} on $V_n$ with bound $A_n$. After arbitrary translations, a subsequence converges vaguely, counting multiplicities, to a frame of bound two on $B$.
\end{lemma}
\begin{proof}
Write $w_V=|\widehat{\one_V}|^2$. The convergence $w_{V_n}\to w_B$ is uniform, since the transforms differ before squaring by at most $|B\setminus V_n|$. From
\[
 w_{V_n}*\mu_{\La_n}=A_n|V_n|
\]
and the strict positivity of $w_B$ near zero we obtain a uniform count bound per unit interval for all sufficiently large $n$. Translation of a frame corresponds to modulation of the input, so the bound is unchanged. Local compactness of counting measures with bounded counts on compact intervals gives a vague limit after passage to a subsequence. Explicitly, one can extract the ordered atom locations in larger and larger compact intervals and take a diagonal subsequence, using only the interiors to identify the limits. Collisions add multiplicities.

For $v\in L^2(B)$ supported in $[-R,R]$ use $v_n=v\one_{V_n}$. The difference $v_n-v$ tends to zero in $L^2$. By \eqref{sobolev} and the count bound,
\[
 \sum_{\lambda\in\La_n}
      |\widehat v_n(\lambda)-\widehat v(\lambda)|^2
 \le C_R\|v_n-v\|_2^2.
\]
For the fixed function $\widehat v$ the same estimate on unit intervals makes the tails of the squared sum uniformly small. Vague convergence now gives the frame identity on the limit for $v$. Truncation is dense in $L^2(B)$. The analysis map on this dense space therefore extends by continuity, and each coordinate of the extension is the stated integral since $|B|<\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{endpoint}]
Put $V=B\cap E$. We may restrict all frames to $V$. In a sufficiently small neighborhood of $(B,2)$ there is a uniform separation of their sites. Otherwise, we could take a sequence as in Lemma~\ref{limits}, translating one occurrence of a collapsing pair to the origin. The limit would have a repeated atom there.

For a frame on $B$ of bound two form the graph with vertices the occurrences and edge $ij$ whenever $i\ne j$ and $w_B(\lambda_i-\lambda_j)>0$. Every component contains an odd cycle. In fact, in a bipartite component each color class is an orthonormal system, since each exponential has norm one. The closed span $H$ of the component is orthogonal to all other components. The two orthogonal projections onto the closed spans of the classes sum to $2I$ on $H$ by the tight frame identity. Since each is a contraction, both equal $I$ on $H$. Replacing this component by two copies of the first class keeps the frame identity on $H$ and on $H^\perp$, and introduces a repeated frequency. This is excluded by hypothesis.

Every vertex can thus be the root of an odd closed walk, by following a path to an odd cycle and retracing the path afterwards. For all sufficiently close $(V,A)$ as above, each root has such a walk with
\[
 \text{length}\le L,\quad
 |\lambda_j-\lambda_{\rm root}|\le L,\quad
 w_V(\lambda_i-\lambda_j)>1/L\quad\text{on its edges},
\]
where $L$ is independent of the frame. Indeed, a sequence failing these bounds with $L\to\infty$, $|B\setminus V|+|A-2|\to0$, could be rooted at zero. The limiting frame has a finite walk at zero. Separation identifies the corresponding finitely many sites in nearby frames. Uniform convergence of the weights preserves strict bounds chosen with slack for that walk, a contradiction.

Set $\kappa=|V|$, $w_{ij}=w_V(\lambda_i-\lambda_j)$. For a finitely supported sequence $a$ we have the exact identity
\begin{align}
 \sum_{i,j}w_{ij}\bar a_i a_j
  &=\sum_{i<j}w_{ij}|a_i+a_j|^2
     +(2\kappa^2-A\kappa)\sum_i|a_i|^2 .\label{walk}
\end{align}
Indeed each row sums to $A\kappa$ and the diagonal is $\kappa^2$. The sums converge by the row bound. For an odd closed walk $i_0,\ldots,i_m=i_0$,
\[
 2a_{i_0}=\sum_{k=0}^{m-1}(-1)^k(a_{i_k}+a_{i_{k+1}}).
\]
Cauchy--Schwarz bounds $4|a_{i_0}|^2$ by $L^2$ times the weighted sum over the traversed edges, counting repetitions. On summing over roots, each edge is used at most $L$ times for any one root and the number of possible roots is uniformly bounded by separation within distance $L$ of one endpoint. Hence the edge term in \eqref{walk} dominates $c\sum|a_i|^2$ for a fixed $c>0$. Shrink the neighborhood so that $|2\kappa^2-A\kappa|<c/2$.

It remains to preserve the lower bound inside a \emph{common compact} frequency region. Choose a compact set $K$ of density points of $B$ contained in $B$ with $|B\setminus K|<\eta$ and put $U=K\cap V$. In each row the total absolute error in replacing $w_V$ by $w_U$ is at most
\begin{equation}\label{trim}
 \sqrt{A|V\setminus U|}
       \left(\sqrt{A|V|}+\sqrt{A|U|}\right).
\end{equation}
To see this, apply Cauchy--Schwarz to the difference of squared moduli and use the frame identity with the three indicators modulated by $e_{\lambda_i}$. Since $|V\setminus U|\le\eta$, choosing $\eta$ small gives operator error less than $c/4$ by symmetry and the row sum estimate. This argument avoids any moment assumption on $B$.

Now $q_B>0$ on $K-K$. Choose bounded symmetric open $S$ containing $(K-K)/2$ with $q_B>0$ on $2\overline S$. After a further shrinkage, $(K-K)/A$ stays in a fixed compact subset of $S$, and $q_V(A\cdot)>0$ on $\overline S$. A fixed smooth even cutoff in $S$ equal to one on that compact subset dominates $q_U(A\cdot)$, provided it is nonnegative. On $A\La$ the Gram entries of this latter weight are $A^{-1}w_U(\lambda_i-\lambda_j)$. Thus the lower estimate just proved and \eqref{normalized}--\eqref{fscale} give both hypotheses of Theorem~\ref{abstract}.

Finally, if one of the finitely many classes persists arbitrarily close to $(B,2)$, translate its normalized representative to be fixed and take a sequence tending to $(B,2)$. The unscaled lists converge to that representative divided by two. Lemma~\ref{limits} puts this limit on $B$ at bound two. Removing the finitely many classes that do not persist proves the assertion.
\end{proof}

\begin{remark}
There is no loss of the edge lower bound when the diagonal term in \eqref{walk} first changes sign. This accounts for the open interval of admissible bounds in the conclusion. The size of this interval can depend on the domain through the walks. No uniform interval over all nonspectral domains is asserted.
\end{remark}

\section{The interval and the sharp threshold}

On an interval we can see separately the loss of local finiteness and the loss of periodicity. We first classify the possibilities up to and including the endpoint.

\begin{prop}\label{intervalclass}
For $E=[0,1]$ and $1\le A<2$ the only solutions of \eqref{frame} are translates of $A^{-1}\Z$. For $A=2$ they are exactly the multiset unions of two translates of $\Z$.
\end{prop}

A single auxiliary fact about a gap of a counting measure suffices. We give the proof because it matters that the gap width is retained, even if a bound on the edge of the gap is unavailable.

\begin{lemma}\label{canonical}
Let $\mu$ be a counting measure on $\R$ with bounded unit counts,
$\mu([u,v))=A(v-u)+O(1)$ uniformly for $u<v$, and
\[
 \widehat{\mu-A\dd x}=0\quad\text{on }(-1,1).
\]
There is a real entire function $F$ with precisely these zeros, with their indicated multiplicities, and a constant $C\ne0$ such that
\[
 P(z)=C^{-1} e(Az/2)F(z)
\]
is bounded on the closed upper half-plane. Its Fourier transform $H$ on the real axis satisfies
\[
 \supp H\subset[0,A],\qquad
 \supp(H-\delta_0)\subset[1,A],\qquad
 \supp H=A-\supp H.
\]
\end{lemma}

\begin{proof}
Let $m$ be the mass at zero and begin with
\[
 F_0(z)=z^m\prod_{\lambda\ne0}
        (1-z/\lambda)\exp(z/\lambda).
\]
Normal convergence off the zeros follows from $\sum_{\lambda\ne0}|\lambda|^{-2}<\infty$. With $Q=F_0'/F_0$ and $\nu=\mu-A\dd x$, at height $y>0$ we have
\[
 Q'(x+iy)=-\sum_\lambda(x+iy-\lambda)^{-2}=(k_y*\nu)(x),
 \qquad k_y(x)=-(x+iy)^{-2}.
\]
The Lebesgue integral of $k_y$ vanishes. Direct integration of an exponential times a linear function on the positive half-line gives
\[
 \widehat k_y(t)=4\pi^2 t e^{-2\pi y t}\one_{t>0}.
\]

Fix $0<d<d'<1$. Remove the part of this multiplier obtained by multiplying by a smooth cutoff supported in $(-1,1)$ and equal to one on $[-d',d']$. Its inverse transform $r_y$ is $O_y((1+x^2)^{-1})$ by convolution with a Schwartz function. It has zero convolution with $\nu$. Indeed approximate $r_y(x)$ by $r_y(x)\phi(x/R)$ with $\phi$ Schwartz of compact Fourier support and $\phi(0)=1$. These are Schwartz functions with transforms supported in the gap for large $R$. Passage to the limit follows from the unit count estimate. For the remaining multiplier, the $L^1$ norms of the function and its first two derivatives are $O_d(e^{-2\pi d y})$ for $y\ge1$ by direct integration, absorbing powers of $y$ in the difference $d'-d$. Two integrations by parts and the count bound now show
\begin{equation}\label{qprime}
 \sup_x |Q'(x+iy)|=O_d(e^{-2\pi d y}).
\end{equation}

By vertical integration $Q$ has a limit as $y\to\infty$, independent of $x$ by horizontal integration of \eqref{qprime}. Its imaginary part is $-\pi A$. Indeed,
\[
 \Im Q(x+iy)=-\int\frac{y}{(x-t)^2+y^2}\dd\mu(t)
            =-\pi A+O(y^{-1}),
\]
since $\nu$ has a bounded primitive by discrepancy and the kernel has total variation $2/y$. If the real part of the limit is $b$, take $F(z)=e^{-bz}F_0(z)$, where the exponential here uses the ordinary real base. The logarithmic derivative of $e(Az/2)F(z)$ is now $O_d(e^{-2\pi d y})$. A holomorphic logarithm exists above the real axis. Integrating vertically and comparing horizontally gives a single limiting logarithm with error of this same order, uniformly in $x$. Exponentiating gives $C\ne0$ with
\begin{equation}\label{upperP}
 P(x+iy)=1+O_d(e^{-2\pi d y})\qquad(y\ge1).
\end{equation}
This holds for each $d<1$ positive with the same $C$.

For $|y|\le1$ each product factor in modulus at $x+iy$ is at most its modulus at $x+i$, including the exponential correction. Thus $F$ is bounded in the strip. Reality gives $|P(x-iy)|=O(e^{2\pi A y})$ for $y\ge1$. To see the support consequences, on compact frequency intervals the Fourier transform of $P(\cdot+iy)$ is $e^{-2\pi y t}H(t)$. This follows by shifting a contour against the transform of a smooth compactly supported test, which decays rapidly in every fixed horizontal strip. Test $H-\delta_0$ against a function supported in $t<d$. Move to height $y$ and multiply the test by $e^{2\pi y t}$. Its inverse transform has $L^1$ norm at most a polynomial in $y$ times $e^{2\pi y\max t}$, where the maximum is on the support. Hence \eqref{upperP} gives zero in the limit. Let $d\uparrow1$. Moving down in the same way shows that $H$ vanishes on $t>A$. The final symmetry follows from $P(x)=(\bar C/C)e(Ax)\overline{P(x)}$ on the real axis.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{intervalclass}]
By the frame equation $w_{[0,1]}*\mu_\La=A$, where $w_{[0,1]}$ is the squared modulus of the Fourier transform of the interval indicator. Its transform is $(1-|t|)_+$. Positivity of the kernel near zero bounds local counts. Lemma~\ref{division}, with the harmless factor $A$ on the right, gives the gap of Lemma~\ref{canonical}. The discrepancy estimate follows by smoothing as in Lemma~\ref{counts}, since only a uniform count bound is needed for the error at the endpoints.

For $A<2$, the gap above zero and the reflected gap below $A$ leave only $0,A$. For $A=2$ they leave $0,1,2$. There are no derivatives of point masses in $H$. Indeed, localizing at one of these points with a smooth frequency cutoff gives a bounded function in physical space by convolution. A distribution supported at one point has inverse transform a polynomial times a character, so the polynomial must be constant. Both endpoint coefficients are nonzero by symmetry and the normalization at zero.

In the first case $P(z)=1+c e(Az)$, and in the second it is a quadratic polynomial in $e(z)$ with constant term one. All roots of the corresponding polynomial are on the unit circle because every nonzero complex number is attained by the exponential and the zeros in $z$ are real. This gives precisely the indicated lists with multiplicity. Conversely a lattice translate with spacing $1/A$ works by restriction of the orthogonal system on $[0,A]$, and the sum of two basis identities gives the assertion for two translates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sharp}]
For $A=2$, take $\Z$ and $\Z+t$ with $0<t<1/2$. The smaller adjacent spacing is $t$, which distinguishes the translation classes.

For $A>2$ choose parameters
\[
 0<\alpha<\min(A/6,A/2-1),\qquad \alpha/A\notin\Q,\qquad 0<c<1.
\]
We use an exponential polynomial of the kind appearing in \cite{KS,AV}. Consider
\[
 F(z)=\cos(\pi A z)+c\cos(2\pi\alpha z).
\]
On each line $\Re z=k/A$ the modulus of the first term is $\cosh(\pi A\Im z)$, strictly greater than that of the second term. The same domination holds on horizontal lines of sufficiently large absolute height since $\pi A>2\pi\alpha$. Rouch\'e's theorem gives one zero counted with multiplicity per vertical strip between consecutive lines. The real endpoint signs alternate, so these zeros are real and simple. They stay a uniform positive distance from the sides since $|\cos(\pi A x)|\le c$ at a real zero. Denote their set by $\La$.

Put $a=A/2-\alpha$, $b=A/2+\alpha$. We have $1<a<b<2a$ and
\[
 2e(Az/2)F(z)=1+c e(az)+c e(bz)+e(Az).
\]
At a sufficiently large fixed height $Y$ the ordinary series for the logarithm of the right side is absolutely convergent, with an absolutely convergent differentiated series. Write it as
$\sum_{s>0}c_s e(sz)$ over the positive elements of the additive semigroup generated by $a,b$. This semigroup is locally finite. The coefficients are real and $c_a=c_b=c$ since $b<2a$.

For a Schwartz function $h$ of compact Fourier support, extended to an entire function by Fourier inversion, the residue theorem gives
\begin{equation}\label{trace}
 \sum_{\lambda\in\La} h(\lambda)
  =A\widehat h(0)-\sum_{s>0}s c_s\big(\widehat h(s)+\widehat h(-s)\big).
\end{equation}
Indeed integrate $hF'/F$ around the rectangle with real parts $\pm n/A$ and imaginary parts $\pm Y$. On the two vertical sides $F'/F$ is bounded independently of $n$ by the strict domination there, and $h$ decays rapidly on this strip. On the upper side,
\[
 F'/F=-\pi i A+2\pi i\sum_{s>0}s c_s e(sz),
\]
and on the lower side the formula is its reflection by complex conjugation. In positive orientation the integral along the lower side runs to the right. After division by $2\pi i$ the constants contribute $A\widehat h(0)$. Integrating each exponential against $h$ and moving that contour back to the real axis gives the stated signs and frequencies. Absolute convergence at height $Y$ justifies integration of the series. Only finitely many terms remain after moving the contours.

Thus the Fourier transform of the counting measure has locally finite support, including $a$ and $b$. A positive period $p$ would imply that the support lies in $p^{-1}\Z$, by transforming the translation identity. But $a/b$ is irrational. Finally, for $u\in C_c^\infty(0,1)$ the Schwartz function $h(x)=|\widehat u(x)|^2$ has transform supported in $(-1,1)$. Since $a>1$, \eqref{trace} reduces to \eqref{frame} by Plancherel. Extension from this dense space follows by the same coordinate argument as in Lemma~\ref{limits}.
\end{proof}

\subsection{A second endpoint criterion}
The preceding proof can use gaps away from zero too. Here the relevant hypothesis concerns just one frame, and multiplicities are allowed.

\begin{theorem}\label{finitelow}
Suppose $|B|=1$ and $\La$ satisfies \eqref{frame} on $B$ at bound two. If
\[
 (0,1)\cap\supp\widehat{\mu_\La}\quad\text{is finite},
\]
then $\La$ is periodic. In particular this holds if the Fourier support of the counting measure is locally finite.
\end{theorem}

\begin{proof}
Write $\mu=\mu_\La$ and $S=\{t:q_B(t)>0\}$. As in the interval proof we have bounded unit counts, discrepancy bounded relative to density two and
\[
 \widehat{\mu-2\dd x}=0\quad\text{on } S .
\]
Only a gap $(-g,g)\subset S$ with $0<g<1$ is assured around zero. Lemma~\ref{canonical} therefore gives a function $P$ with zeros $\La$ and transform $H$ supported in $[0,2]$, symmetric in support about one, and
\[
 H=\delta_0+J,\qquad \supp J\subset[g,2].
\]
Indeed apply the lemma to the sites $g\La$ of density $2/g$, then replace the argument of the resulting function by $gz$. We retain exponential convergence to one at large positive heights. The logarithmic second derivative of $P$ equals $Q'$ from the proof there for the original sites, since linear terms in the logarithm have no effect.

Define distributions by the locally finite convolution series
\[
 L=\sum_{j\ge1}\frac{(-1)^{j+1}}{j}J^{*j},\qquad
 H=\delta_0+\sum_{j\ge1}\frac{L^{*j}}{j!}.
\]
The second equality is the formal exponential identity. All operations are valid on each bounded interval, since the $j$th term of either series starts at $jg$. We claim
\begin{equation}\label{logeq}
 tL=-\widehat\mu\quad\text{on }(0,\infty).
\end{equation}
At a sufficiently large fixed height $y$, $|P(\cdot+iy)-1|<1/2$ uniformly. The ordinary logarithm series converges uniformly there. Each term has transform given by convolution of copies of $e^{-2\pi y t}J$, a compactly supported distribution, so the transform of this logarithm is locally $e^{-2\pi y t}L$. Taking two horizontal derivatives multiplies it by $-4\pi^2t^2$. The formula for $Q'$ gives instead $4\pi^2 t e^{-2\pi y t}\widehat\mu$ on $t>0$. This last transform can be taken after convolution with a Schwartz function having Fourier support compactly in $t>0$. The localized kernel is Schwartz by the multiplier formula, and associativity follows from the count bound and the quadratic decay of $k_y$. Comparison proves \eqref{logeq}.

The assumption and \eqref{logeq} give finite support of $L$ in $(0,1)$. Hence the exponential series gives finite support of $H$ there. Indeed all factors are supported in $[g,\infty)$, so only the restriction of $L$ to $(0,1)$ contributes to these frequencies. Symmetry and compactness give finite support on the entire line. Boundedness of $P$ on the real axis excludes derivatives of masses as in Proposition~\ref{intervalclass}. Thus $P$ is an exponential polynomial with frequencies including zero and two. We show that these frequencies are commensurable.

Choose an integral basis for the additive subgroup of $\R$ generated by the frequencies. It exists because the group is finitely generated and torsion free. The frequencies are now lattice vectors in $\Z^r$ and their original real values are given by a linear functional $\ell$ on $\R^r$, injective on the lattice. Their convex hull $D$ is centrally symmetric since reflection of a frequency in one subtracts its vector from the vector of height two. The origin is the unique lowest vertex.

Take an edge of $D$ incident with the origin. Write the other endpoint as $m v$ with $v$ a primitive integral vector, $a=\ell(v)>0$ and $m\ge1$. The terms on this edge, in the variable $w=e(az)$, have polynomial
\[
 R(w)=\prod_{j=1}^m(1-u_jw),\qquad u_j\ne0.
\]
The constant is one and the coefficient of $w^m$ is nonzero. For every positive integer $k$ the coefficient of the mass of $L$ at $ka$ is
\[
 -\frac{1}{k}\sum_{j=1}^m u_j^k .
\]
Indeed, any sum of the nonzero frequency vectors having height $ka$ equals $kv$ by lattice injectivity. A linear functional exposing the edge takes value zero on the edge and strictly positive values on every frequency vector off it. Hence all summands are on the edge. In dimension one this is automatic. The desired coefficient is consequently the coefficient of $w^k$ in the formal logarithm of $R$.

By \eqref{logeq} these power sums vanish whenever $ka\in S$. For almost every $x\in[0,a)$ each positive difference $k$ in the integer fibre
\[
 I_x=\{j\in\Z:x+ja\in B\}
\]
has $ka\in S$, by the overlap identity in Proposition~\ref{fibres} and countability. On any finite ordered subset of $I_x$ the matrix
\[
 \left(\sum_{j=1}^m u_j^{\,l-l'}\right)_{l,l'}
\]
is triangular with diagonal $m$. It is a sum of $m$ rank-one matrices, so its size is at most $m$. This argument only uses positive differences and does not assume $|u_j|=1$. Integrating the fibre bound gives $1\le ma$.

Thus every neighbor of the origin has height at least one. A vertex of smallest strictly positive height is a neighbor of the origin. Indeed the cone of directions into the polytope at a vertex is generated by its incident edge directions, as seen by slicing off the vertex by a nearby separating hyperplane. At a vertex other than the minimum at least one of those directions must decrease height. It follows that all vertices other than the two extreme ones would have height one, by reflection. Such a lattice vector must be half the top vector by injectivity, and so cannot be a vertex. Consequently $D$ is a segment. Its integral points lie in a rank-one subgroup, which proves that $P$, and hence its zero multiset, is periodic.
\end{proof}

In particular Theorem~\ref{sharp} gives a sharp threshold for individual periodicity within the class of frames having locally finite Fourier support. For general counting measures no condition on the Fourier support beyond the overlap region is automatic in our argument.
\section{Examples and remaining questions}
Consider a partition of $(0,1]$ into $I_j=(2^{-j},2^{1-j}]$ for $j\ge1$, and let
\[
 B=\bigcup_{j\ge1}(I_j+2^{j^2}).
\]
Reduction modulo one maps $B$ measure preservingly and bijectively onto a fundamental domain up to null sets. Hence $\Z$ tiles with $B$ and is a spectrum. For each $s>0$ the moment of order $s$ dominates $\sum_j2^{-j}2^{s j^2}$ and is infinite. Theorems~\ref{main} and \ref{family} still apply. In particular no alterations of the tails of this construction on sets of measure tending to zero can produce normalized spectra with least periods tending to infinity. This conclusion holds even if those alterations destroy the displayed fundamental domain structure.

The argument for level one uses disjointness of every pair of distinct translates. For higher levels, upper bounds on the overlap multiplicity give upper norm estimates, while our interpolation step requires a lower estimate. Even two translated copies of a single tiling illustrate the difficulty. The relative shift is arbitrary, and the combined list need not admit a uniform separation bound as the shift varies.

At redundancy two there remains a question outside Theorem~\ref{endpoint}. A repeated-site frame can coexist with simple frames, and passage to limits can turn a simple frame into a nonsimple one. For the interval Proposition~\ref{intervalclass} resolves this issue by a single connected Fourier gap. For a general set of measure one the component of $\{q_B>0\}$ containing zero can be arbitrarily short. It would be useful to know whether every individual frame of bound two is periodic in this generality. A positive answer would still leave the possibility of infinitely many translation classes, even for a fixed bounded set.


\begin{thebibliography}{99}
\raggedright
\bibitem{ACV} L. Alon, A. Cohen and C. Vinzant,
\emph{Every real-rooted exponential polynomial is the restriction of a Lee--Yang polynomial}, \arx{2303.03201}.

\bibitem{AV} L. Alon and C. Vinzant,
\emph{Gap distributions of Fourier quasicrystals via Lee--Yang polynomials}, \arx{2307.13498}.

\bibitem{BM} D. Bose and S. Madan,
\emph{Spectrum is periodic for $n$-intervals}, \arx{1002.4525}.

\bibitem{CM} E. M. Coven and A. Meyerowitz,
\emph{Tiling the integers with translates of one finite set}, \arx{math/9802122}.

\bibitem{DL} D. E. Dutkay and C.-K. Lai,
\emph{Some reductions of the spectral set conjecture to integers}, \arx{1301.0814}.

\bibitem{FMM} B. Farkas, M. Matolcsi and P. M\'ora,
\emph{On Fuglede's conjecture and the existence of universal spectra}, \arx{math/0612016}.

\bibitem{FS} X.-Y. Fu and Z.-J. Song,
\emph{Rational spectra for finite Hadamard pairs and bounded spectral sets on the real line}, \arx{2607.19858}.

\bibitem{Fug} B. Fuglede,
\emph{Commuting self-adjoint partial differential operators and a group theoretic problem}, J. Funct. Anal. \textbf{16} (1974), 101--121.

\bibitem{GGRT} J. Greb\'ik, R. Greenfeld, V. Rozho\v n and T. Tao,
\emph{Measurable tilings by abelian group actions}, \arx{2203.01511}.

\bibitem{GK} K. Gr\"ochenig and A. Klotz,
\emph{Noncommutative approximation: Inverse-closed subalgebras and off-diagonal decay of matrices}, \arx{0904.0386}.

\bibitem{Hu} W. Hu, C. Li, C. Wang, E. Wang, J. Wu and F. Zhu,
\emph{Integer tiles are spectral sets: a proof of the Coven--Meyerowitz conjecture}, \arx{2609.14026}.

\bibitem{Huang} X. Huang,
\emph{Redundancy in exponential sampling on nonspectral sets}, \arx{2612.28816}.

\bibitem{IK} A. Iosevich and M. N. Kolountzakis,
\emph{Periodicity of the spectrum in dimension one}, \arx{1108.5689}.

\bibitem{Kint} M. N. Kolountzakis,
\emph{Periodicity of the spectrum of a finite union of intervals}, \arx{1102.5557}.

\bibitem{KLag} M. N. Kolountzakis and J. C. Lagarias,
\emph{Structure of tilings of the line by a function}, Duke Math. J. \textbf{82} (1996), 653--678.

\bibitem{KLnp} M. N. Kolountzakis and N. Lev,
\emph{On non-periodic tilings of the real line by a function}, \arx{1505.06833}.

\bibitem{KLsurvey} M. N. Kolountzakis and N. Lev,
\emph{Tiling by translates of a function: results and open problems}, \arx{2009.09410}.

\bibitem{KS} P. Kurasov and P. Sarnak,
\emph{Stable polynomials and crystalline measures}, \arx{2004.05678}.

\bibitem{LS} J. C. Lagarias and S. Szab\'o,
\emph{Universal spectra and Tijdeman's conjecture on factorization of cyclic groups}, J. Fourier Anal. Appl. \textbf{7} (2001), 63--70.

\bibitem{LWline} J. C. Lagarias and Y. Wang,
\emph{Tiling the line with translates of one tile}, Invent. Math. \textbf{124} (1996), 341--365.

\bibitem{LWfinite} J. C. Lagarias and Y. Wang,
\emph{Spectral sets and factorizations of finite abelian groups}, J. Funct. Anal. \textbf{145} (1997), 73--98.

\bibitem{NOU} S. Nitzan, A. Olevskii and A. Ulanovskii,
\emph{Exponential frames for unbounded sets}, \arx{1410.5693}.

\bibitem{PW} S. Pedersen and Y. Wang,
\emph{Universal spectra, universal tiling sets and the spectral set conjecture}, Math. Scand. \textbf{88} (2001), 246--256.

\bibitem{Pra} J. Prajapati,
\emph{Coven--Meyerowitz T2 necessity through coprime stripe collapse}, \arx{2609.22280}.

\bibitem{RW} D. Richeson and J. Wiseman,
\emph{Positively expansive homeomorphisms of compact spaces}, \arx{math/0308294}.

\bibitem{Wiener} N. Wiener,
\emph{Tauberian theorems}, Ann. of Math. (2) \textbf{33} (1932), 1--100.
\end{thebibliography}
\end{document}